\documentclass[10pt]{article}
\usepackage[margin=0.86in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Eventual quasipolynomiality of the greedy Bh sequence},
  pdfauthor={Sarvesh Kapre}}
\newtheorem{theorem}{Theorem}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}

\title{Eventual quasipolynomiality of the greedy \(B_h\) sequence}
\author{Sarvesh Kapre}
\date{December 12, 2026}
\begin{document}
\maketitle

\begin{abstract}
For each fixed \(k\ge1\), the \(k\)-th positive element of the greedy
\(B_h\) set is eventually a quasipolynomial in \(h\), with degree \(k-1\)
on every residue class. The proof uses the fact that, in the range where
the next greedy element can lie, a collision uses a bounded number of
copies of the proposed element. This makes the greedy step a
one-parameter Presburger minimum. A Lean formalization verifies the
result against the multiset definition. As explicit examples, we give the
six quartics for the fifth positive term, including its exception at
\(h=4\), and the thirty quintics for the sixth positive term. Their
leading coefficients in \(h\) are \(1/3\) and \(8/45\), respectively.
\end{abstract}

\section{Statement}

A set of nonnegative integers is a \(B_h\) set if distinct multisets of
\(h\) elements have different sums. The greedy sequence starts with
\(\gamma_0(h)=0\). Having chosen \(\gamma_0(h),\ldots,\gamma_k(h)\),
it adjoins the least integer \(x>\gamma_k(h)\) for which the enlarged set
is still \(B_h\). O'Bryant gives the first several formulas and discusses
possible quasipolynomial behavior at higher positions \cite[Section~7]{obryant}.
We show that eventual quasipolynomial behavior holds at every fixed
position. The modulus and cutoff may depend on that position.
O'Bryant already obtained upper and lower bounds of order \(h^{k-1}\).
Here we determine the form of the dependence on \(h\) within each
progression.

\paragraph{Related work.}
The public notes of Agent~25 in the FlareZ123/sniper project and of
Blake Stone give the same fixed-position theorem, including the exact
degree, by bounding multiplicities and using parametric Presburger
arithmetic \cite{sniper,stone}. Agent~25 also gives matching formulas
for the fifth and sixth terms \cite{sniper}. A separate Lean proof of the
fifth term appears in \cite{estrella}. We give a Lean formalization of
all three results, including a reduction to ordinary Presburger
semilinearity for the general theorem. We make no claim of priority.

\begin{theorem}
For every fixed \(k\ge1\), there are a modulus \(M\ge1\), a cutoff \(H\),
and polynomials \(P_0,\ldots,P_{M-1}\in\Q[X]\) of degree \(k-1\)
such that
\[
 \gamma_k(h)=P_r(h)
 \qquad\text{if }h\ge H\text{ and }h\equiv r\pmod M.
\]
\end{theorem}

\section{Collision multiplicities}

For \(k\ge1\) the values \(\gamma_k(h)\) have order \(h^{k-1}\), with
constants depending only on \(k\). The upper bound follows from
\(\gamma_1(h)=1\) and
\[
 \gamma_{k+1}(h)\le h\gamma_k(h)+1.
\]
To see this inequality, cancel common copies of the candidate in a
putative collision. Equal numbers of copies on both sides would give
a collision in the preceding set after the copies are replaced with
zeros. If the numbers differ, the side with no remaining copy has
sum at most \(h\gamma_k(h)\). The candidate \(h\gamma_k(h)+1\) is
therefore admissible. Induction gives
\(\gamma_k(h)\le(h+1)^{k-1}\).

For a lower bound, assign each positive term a multiplicity between zero
and \(\lfloor h/k\rfloor\). Fill each multiset with zeros. The sums are distinct and lie in
\([0,h\gamma_k(h)]\), so
\[
 (\lfloor h/k\rfloor+1)^k\le h\gamma_k(h)+1.
\]
Consequently \(h^{k-1}\le2k^k\gamma_k(h)\) for \(h\ge1\).
The bounds also justify the existence of the minimum at every stage.

Fix \(k\ge1\). For \(x>\gamma_k(h)\), failure of the \(B_h\) condition
is equivalent to the existence of an integer \(s\ge1\) and
multiplicity vectors \(u,v\in\N^k\) satisfying
\begin{equation}\label{eq:collision}
 sx+\sum_{i=1}^k v_i\gamma_i(h)=\sum_{i=1}^k u_i\gamma_i(h),
 \qquad \sum_i u_i\le h,\qquad s+\sum_i v_i\le h .
\end{equation}
One direction follows by cancellation and exchange of sides. In the
reverse direction, take \(s\) copies of \(x\) on the left and pad both
multisets with zeros. The multisets are distinct because \(x\) is a new
element. In particular, a collision implies \(sx\le h\gamma_k(h)\).

Set \(A=2(k+1)^{k+1}\). The lower bound for the next term allows the
search for \(\gamma_{k+1}(h)\) to be restricted to \(Ax\ge h^k\).
Within this range, the upper bound for \(\gamma_k(h)\) gives
\[
 sx\le h\gamma_k(h)\le 2^k h^k,\qquad
 s\le A2^k.
\]
The last upper bound depends on \(k\) alone.

\section{The induction}

The first positive term is constant. Assume the result on eventual
quasipolynomiality for the first \(k\) terms. Fix a common modulus \(M\)
for their periods, fix \(0\le r<M\), and put \(h=Mt+r\). For sufficiently
large \(t\), each preceding \(\gamma_i(h)\) is a rational polynomial in
\(t\). After clearing denominators, testing \eqref{eq:collision} for a
\emph{fixed} \(s\) uses linear equations and inequalities in the variables
\(x,u,v\), with coefficients that are integer polynomials in \(t\).
Taking the finite disjunction over \(1\le s\le A2^k\) expresses the
failure of admissibility. Testing \(x>\gamma_k(h)\), \(Ax\ge h^k\), and
the nonexistence of a smaller admissible candidate in this range uses
the same language.

For all large \(t\) this one-parameter Presburger family consists of
singletons. The choice theorem of Bogart, Goodrick and Woods \cite[Theorem~1.15, Property~3]{bgw}
implies that the unique element
\(\gamma_{k+1}(Mt+r)\) is eventually a quasipolynomial in \(t\).
Take a common refinement of these finitely many moduli, and use
\(t=(h-r)/M\) to express the constituent formulas in \(h\).
This completes the induction. The two-sided growth bounds on each
infinite progression imply that all constituent polynomials have
degree exactly \(k\) for \(\gamma_{k+1}\).

\section{Exact formulas at two positions}\label{examples}

The structural theorem determines the degree at each fixed position.
To identify individual constituents, one must also find the first
admissible integer. The following examples record those extra computations.
We count positive elements, so that \(\gamma_5\) is the sixth entry when
the initial zero is included.

\paragraph{The fifth positive term.}
Write \(G=\gamma_5(h)\) and \(r=h\bmod6\). For \(h\ge1\), apart from
\(h=4\), O'Bryant's Conjecture~9 gives the following formula, now proved
by the signed-count certificates \cite{quartic}. With the coefficients below, it reads
\[
G=(2h^4+b_rh^3+c_rh^2+d_rh+e_r)/6.
\]
\[
\begin{array}{c@{\qquad}rrrrrr}
\toprule
r &0&1&2&3&4&5\\
\midrule
b_r&5&5&4&7&6&6\\
c_r&8&7&10&5&6&6\\
d_r&7&7&6&9&8&8\\
e_r&6&9&4&3&8&6\\
\bottomrule
\end{array}
\]
At \(h=4\), the polynomial gives \(172\) and the first admissible
integer is \(153\). The certificate proves admissibility at the proposed
value and constructs a collision for every smaller candidate above
\(\gamma_4(h)\), using signed representations in the preceding weights.

\paragraph{The sixth positive term.}
Let \(h=30n+r\) with \(0\le r<30\). Write \(r=6k+i\)
with \(0\le i<6\). Define \(A=h+1\), \(C=hA+1\),
\(m=\lceil h/2\rceil\) and \(D=mC+mA+e\), where \(e=m+1\)
for even \(h\) and \(e=-m\) for odd \(h\). The first four positive
terms are \(1,A,C,D\), using the formula of Nathanson and O'Bryant
for the fourth term \cite{nathanson}. For \(h\ge11\), write
the preceding quartic \(\gamma_5(h)\) as
\[
 G=QD+VC+UA+J,\qquad
 Q=20n+4k+\alpha_i,\quad V=5n+k+\beta_i,\quad U=5n+k+\eta_i .
\]
For even \(h\), \(J=5n+k+\tau_i\), and for odd \(h\),
\(J=25n+5k+\tau_i\). The constants in this representation are
\[
\begin{array}{c|rrrrrr}
i&0&1&2&3&4&5\\ \hline
\alpha_i&0&0&1&2&3&3\\
\beta_i &0&1&1&0&0&1\\
\eta_i  &0&0&0&1&1&1\\
\tau_i  &1&2&1&3&2&5
\end{array}
\]
The expression for \(G\) follows by substitution in the
six quartics of O'Bryant's Conjecture 9 \cite{obryant,quartic}.

\begin{theorem}
For every \(h\ge11\), put
\((p,q,v,u,j)=n\,s_r+b_r\), with \(s_r,b_r\) from Table~\ref{tab:digits}.
Then
\[
 \gamma_6(h)=pG+qD+vC+uA+j .
\]
At \(h=1,\ldots,10\) the values in order are
\(6,30,124,368,926,2214,4181,8043,13818,23614\).
\end{theorem}

On each constituent, \(D=13500n^3+O(n^2)\) and
\(G=270000n^4+O(n^3)\). The coefficient of \(n^5\) is
\(16\cdot270000=4320000\). Dividing by \(30^5\) gives the coefficient
\(8/45\) in the original parameter.

For example, when \(h=30\), the digits in the first row of
Table~\ref{tab:digits} give \((16,5,7,24,3)\). Here the weights are
\(G=293736\), \(D=14446\), \(C=931\), and \(A=31\), giving
\(\gamma_6(30)=4779270\). The formula agrees with all 33 entries
computed by Paul Voutier in O'Bryant's table \cite[Section 4]{obryant}.
The values for its three blank entries, at \(h=34,35,36\), are respectively
\(8{,}881{,}582\), \(10{,}019{,}233\), and \(11{,}585{,}681\).
For \(h\ge30\), the proposed value \(X\) satisfies \(X\ge pG\)
and \(2p>h\) on every row. The capacity bound \(sX\le hG\) from
\eqref{eq:collision} therefore leaves only \(s=1\). For minimality,
successive Euclidean divisions by the preceding weights give a
mixed-radix representation of each smaller candidate. Two representations
of the same integer differ by carries. The two multiplicity budgets
bound the four carries, in order, by the intervals
\([-1,2],[-3,3],[-5,5],[-7,7]\).
On each progression the signed counts are affine functions of \(n\)
for fixed carries at the proposed digits. A violated budget is certified
for all \(n\ge1\) by its value at one and its slope.
The four carry intervals give \(4\cdot7\cdot11\cdot15=4620\) tuples
per progression. For smaller candidates, a subdivision of the digit
region supplies a valid collision throughout each nonempty piece.
The parameters below thirty are checked separately.
The two-copy identity
\[
  2\cdot13807+5\cdot91+2\cdot1=9\cdot3119
\]
shows why the multiplicity \(s\) matters even in a small example.
For \(h=9\) this excludes \(13807\), below the greedy value \(13818\).

\section{Formal verification}

The Lean proof uses a bounded reduction to ordinary Presburger
semilinearity. On the progression \(h=Mt+r\), the greedy value and all
multiplicities relevant to \eqref{eq:collision} are less than a fixed
power of \(t\) for sufficiently large \(t\). Potential competitors in
the minimum test are bounded by the candidate. Express each bounded
variable as a fixed-length string of base-\(t\) digits.

After expansion, an equality test is a sum
\(\sum_i e_i t^i=0\), where the \(e_i\) are affine in the digits and
\(|e_i|\le Ct\) for a fixed \(C\). This is equivalent to the existence
of successive carries with \(e_i+c_i=t c_{i+1}\), initial and final
carry zero, and \(|c_i|\le2C\) when \(t\ge2\). For a weak inequality,
use Euclidean quotients as carries and require that the final carry be
nonnegative. The same bound on the carries applies. A finite
disjunction over carries leaves ordinary Presburger formulas for
these tests. Boolean operations and projection handle the remaining
bounded quantifiers.

The result is a semilinear graph from \(t\) to the digits of the
minimum. Within any linear component of a single-valued graph,
all nonzero periods are proportional in their output coordinates
to their input coordinate. Indeed, if two periods have positive
input steps \(a,b\), traversing the first period \(b\) times and the
second \(a\) times reaches the same input, so the outputs agree.
A period with zero input step has zero output. Thus on each linear
component the output is an affine function of the input. The component
domains are ultimately periodic, so refining their periods makes
every digit eventually affine on each class. Recombining the digits
recovers the eventual polynomial. This formal argument uses the
ordinary Presburger semilinearity theorem in Mathlib and proves
the bounded reduction directly.

The following Lean declarations concern the greedy multiset construction.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
Every fixed term & \texttt{GreedyQuasipolynomial.greedy\_terms\_exact\_degree}\\
Fifth positive term & \texttt{A369818.source\_formula}\\
Sixth positive term & \texttt{A369819.a369819\_all\_indices}
\end{tabular}
\end{center}
The archived Lean proof supplement \cite{software} contains
195 Lean modules and a replay script. The README gives the
commands for Lean 4.33.1 and the pinned Mathlib checkout. The script
checks all three declarations for dependence on only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\begin{table}[!ht]
\centering
\small
\begin{tabular}{rcc}
\toprule
\(r\)&\(s_r\)&\(b_r\)\\
\midrule
0 & \((16, 6, 7, 23, 1)\) & \((0, -1, 0, 1, 2)\) \\
1 & \((16, 8, 6, 18, 24)\) & \((0, 0, 1, 1, 2)\) \\
2 & \((16, 6, 1, 7, 23)\) & \((1, 0, 1, 0, 3)\) \\
3 & \((16, 6, 7, 23, 7)\) & \((1, 0, 0, 3, 1)\) \\
4 & \((16, 6, 7, 23, 1)\) & \((2, 0, 0, 4, 3)\) \\
5 & \((16, 8, 6, 18, 24)\) & \((2, 1, 2, 3, 5)\) \\
6 & \((16, 6, 1, 7, 23)\) & \((3, 1, 1, 1, 6)\) \\
7 & \((16, 6, 7, 23, 7)\) & \((4, 0, 2, 6, 2)\) \\
8 & \((16, 6, 1, 7, 23)\) & \((4, 2, 1, 1, 7)\) \\
9 & \((16, 6, 7, 23, 7)\) & \((4, 1, 2, 8, 2)\) \\
10 & \((16, 6, 7, 23, 1)\) & \((5, 1, 2, 9, 3)\) \\
11 & \((16, 8, 6, 18, 24)\) & \((5, 3, 3, 7, 10)\) \\
12 & \((16, 6, 7, 23, 1)\) & \((6, 2, 3, 10, 2)\) \\
13 & \((16, 6, 1, 23, 7)\) & \((7, 2, 1, 10, 4)\) \\
14 & \((16, 6, 1, 7, 23)\) & \((7, 3, 1, 3, 12)\) \\
15 & \((16, 8, 6, 18, 24)\) & \((7, 4, 4, 9, 13)\) \\
16 & \((16, 6, 7, 23, 1)\) & \((8, 3, 3, 13, 3)\) \\
17 & \((16, 6, 7, 23, 7)\) & \((9, 2, 4, 14, 4)\) \\
18 & \((16, 6, 1, 7, 23)\) & \((9, 4, 1, 4, 15)\) \\
19 & \((16, 6, 7, 23, 7)\) & \((10, 3, 5, 15, 5)\) \\
20 & \((16, 6, 1, 7, 23)\) & \((11, 3, 2, 4, 17)\) \\
21 & \((16, 8, 6, 18, 24)\) & \((10, 6, 5, 13, 18)\) \\
22 & \((16, 6, 7, 23, 1)\) & \((11, 4, 5, 18, 3)\) \\
23 & \((16, 6, 7, 23, 7)\) & \((12, 4, 5, 18, 6)\) \\
24 & \((16, 6, 1, 7, 23)\) & \((13, 4, 2, 5, 20)\) \\
25 & \((16, 6, 1, 23, 7)\) & \((13, 5, 1, 19, 7)\) \\
26 & \((16, 6, 1, 7, 23)\) & \((14, 5, 1, 6, 21)\) \\
27 & \((16, 6, 7, 23, 7)\) & \((14, 4, 6, 22, 6)\) \\
28 & \((16, 6, 7, 23, 1)\) & \((15, 4, 6, 23, 4)\) \\
29 & \((16, 6, 7, 23, 7)\) & \((15, 5, 7, 23, 7)\) \\
\bottomrule
\end{tabular}
\caption{Affine digits in the order \((p,q,v,u,j)\), with \(h=30n+r\).}
\label{tab:digits}
\end{table}

\noindent\textbf{Disclosure.} Sarvesh Kapre directed the research and
followed the full mathematical argument. OpenAI Codex developed proof
arguments, generated the Lean sources and replay code, and drafted
the manuscript.

\end{document}